\documentclass[11pt,a4paper]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage[hidelinks,breaklinks,hypertexnames=false]{hyperref}
\usepackage{enumitem}
\hypersetup{pdftitle={Exception-Free First Coefficient Crossings in Bounded Collatz Corridors},
  pdfauthor={Elias De Jes\'us},pdfsubject={Terras's coefficient stopping time problem},
  pdfkeywords={Collatz, Terras, first coefficient crossing, Farey fractions}}
\theoremstyle{plain}\newtheorem{theorem}{Theorem}\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}

\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\mean}{\operatorname{mean}}
\newcommand{\HH}{H_2}
\title{Exception-Free First Coefficient Crossings\\ in Bounded Collatz Corridors}
\author{Elias De Jes\'us\\ \textit{Independent Researcher}\\
ORCID \href{https://orcid.org/0009-0007-0190-9143}{0009-0007-0190-9143}}
\date{28 December 2026\\[4pt]
  \href{https://doi.org/10.5281/zenodo.25736489}%
       {\texttt{doi:10.5281/zenodo.25736489}}}
\begin{document}\maketitle

\begin{abstract}
For the shortcut Collatz map $T(n)=n/2$ at even inputs and $T(n)=(3n+1)/2$ at
odd inputs, write $\rho_i=3^{d_i}/2^i$, where $d_i$ counts the odd inputs among
the first $i$ steps. We prove unconditionally that for every starting integer $m\ge2$, if
$\rho_i$ first falls below one at a finite time $\tau$ and all preceding
coefficients are at most $3.2395$, then $T^\tau(m)<m$. There is no restriction
on the size of $m$ or the number of odd runs.

The proof combines Rhin's explicit lower bound for $|q\log 2-p\log 3|$ with
an exact count of parity blocks normalised at their minimum coefficient.
Iterating the count with certified Farey bounds leaves just the $37$ integers
$2\le m\le38$ to check directly. In particular, every nontrivial positive
shortcut cycle has maximum-to-minimum ratio greater than $3.2395$.

Two separate estimates for linear forms in logarithms extend the conclusion.
Under \eqref{P} the cap is $10/3$, recovering the cycle ratio bound of
rStation paper~181 without assuming convergence over a previously verified
range of starting values. Under \eqref{E} the cap is $3.70$. All three
exception-free results use computer-assisted proofs with exact arithmetic.

More generally, if $\mu(\log_3 2)\le M$ and $Mh(K)<1$, where $h(K)$ is the
growth rate defined in Section~1, only finitely many starting integers can
fail to descend at a finite first crossing with preceding coefficients at most
$K$. The same finiteness conclusion holds for positive cycles with
maximum-to-minimum ratio at most $K$. For $M=3$ and $M=2$ the respective
strict thresholds are $3^{4/3}$ and $5.7544603800\ldots$. For the partial
map of Yolcu, Aaronson and Heule, the exponent-two hypothesis also bounds
the number of preceding multipliers below a growing threshold.
\end{abstract}

\section{What is being asked}
Write $T(n)=n/2$ at even inputs and $T(n)=(3n+1)/2$ at odd inputs, and fix an integer
$n_0=m\ge2$ with $n_{i+1}=T(n_i)$. For the parity word of the first $i$ input states let
\[
 d_i=\#\{0\le u<i:n_u\text{ odd}\},\qquad
 \rho_i=3^{d_i}2^{-i},\qquad
 \tau=\inf\{i\ge1:\rho_i<1\},
\]
the infimum of the empty set being infinity. Induction gives the affine identity
\begin{equation}\label{eq:affine}
 2^iT^i(m)=3^{d_i}m+C_i,
\end{equation}
with $C_i$ a nonnegative integer depending only on the word, so $n_i\ge m\rho_i$ and the orbit
cannot drop below $m$ before $\tau$. Terras's conjecture on coefficient stopping time asks
whether $n_\tau<m$ whenever $\tau$ is finite \cite{terras1976,rozier2026}. We study the
exceptional set
\[
 \mathcal F_K=\{m\ge2:\tau<\infty,\ n_\tau\ge m,\ \rho_i\le K\ \text{for}\ 0\le i<\tau\}.
\]
The interval $[1,K]$ is a corridor for the \emph{coefficients}. A state may still exceed $Km$,
because the odd branch carries an additive term. The restriction $m\ge2$ is needed and not
merely conventional: the seed $1$ runs $1\to2\to1$ with $\tau=2$ and $n_\tau=1\ge m$, so it
fails in the sense above. It is the minimum of the trivial cycle and is excluded throughout,
here and in every statement below.

Our main result removes the exceptions outright for narrow corridors.

\begin{theorem}[main result, unconditional]\label{headline}
$\mathcal F_{6479/2000}=\varnothing$: no starting integer $m\ge2$ fails at a finite
first coefficient crossing when every preceding coefficient is at most
$6479/2000=3.2395$. No bound is imposed on the number of odd runs or on the size
of $m$. The same holds for every cap $K\le6479/2000$, and consequently
every nontrivial positive cycle $C$ of the shortcut map satisfies
\[
 \frac{\max(C)}{\min(C)}>\frac{6479}{2000}=3.2395 .
\]
\end{theorem}

The cycle bound follows by starting at the minimum of a cycle.
The stronger ratio bound $10/3$ in \cite{lyapunov2026} uses a previously
verified range of Collatz starting values. The proof here uses no such
range. Section~\ref{sec:open} compares the two arguments.

The results have different hypotheses and conclusions.
\begin{enumerate}[nosep,label=(\roman*)]
\item Theorem~\ref{headline}, proved as Theorem~\ref{empty}, uses Rhin's
published estimate. It reduces the length to $t\le18$ and the seed to $m\le38$.
\item Theorem~\ref{empty103} gives the cap $10/3$ under \eqref{P} from
\cite[Appendix~C]{lyapunov2026}. The accompanying code checks the finite
part of that estimate and numerical ingredients of its analytic proof.
\item Theorem~\ref{emptyE} gives the cap $3.70$ under the separate
hypothesis \eqref{E}. Neither \eqref{P} nor \eqref{E} enters the proof of
Theorem~\ref{headline}.
\item Theorem~\ref{main} gives finiteness for a range of caps without
locating the possible exceptions.
\end{enumerate}

Write $\alpha=\log_3 2$, $\delta=1-\alpha$, $c=2-\log_2 3$ and $w=\log_3(K/3)$.
For $1\le K<6$ put $x_+=\max(x,0)$ and define
\[
 h(K)=w_+-c(w-\delta)_+.
\]
For $3\le K<6$ this is the base-two exponential growth rate of the admissible parity
words. For smaller caps the value zero suffices as an upper bound by inclusion.

\begin{theorem}[finiteness by irrationality exponent]\label{main}
Let $M\ge2$ satisfy $\mu(\alpha)\le M$, where $\mu$ denotes the irrationality exponent.
For every fixed $1\le K<6$ with $Mh(K)<1$, the set $\mathcal F_K$ is finite.
There are also only finitely many positive cycles of $T$, up to cyclic shift,
whose largest and smallest states have ratio at most $K$.
\end{theorem}

Table~\ref{tab:thresholds} gives the strict thresholds $K_M$ from
Proposition~\ref{scope}. Each example lies below its threshold. Only the last two rows
require the recent results.
\begin{table}[htbp]\centering
\caption{Strict caps $K_M$ obtained from an upper bound $M$ for $\mu(\log_3 2)$.}
\label{tab:thresholds}
\begin{tabular}{@{}lclc@{}}
\toprule
Source of the bound & $M$ & $K_M$ (require $K<K_M$) & Example $K$\\
\midrule
Rhin, explicit \cite{rhin,wald} & $14.3$ & $3.2395626069\ldots$ & $63/20$\\
Rhin, asymptotic \cite{rhin,wald} & $8.616$ & $3.4079831977\ldots$ & $17/5$\\
Wu and Wang via \cite{fqq,wuwang} & $5.117$ & $3.7184644514\ldots$ & $37/10$\\
Chudnovsky or Jha \cite{chud,jha} & $3$ & $3^{4/3}=4.3267487109\ldots$ & $43/10$\\
Huang via OpenAI \cite{huang2026,openai2026} & $2$ & $5.7544603800\ldots$ & $23/4$\\
\bottomrule
\end{tabular}
\end{table}
The theorem allows exceptions. It gives no conclusion for seeds with no crossing or for
families whose necessary caps grow without bound. The count in Section~3 and the
approximation extracted from a failure in Lemma~\ref{segment} use no exponent bound.

\begin{remark}[two different restrictions]
The author's earlier bound \cite{dejesus2026} restricts the number of maximal
runs of odd inputs. The preprints \cite{rstation143,rstation421} report bounds of
$86$ and $146$ such runs, respectively. Here we bound the prefix coefficients
and allow arbitrarily many runs. For the partial map of Section~\ref{sec:yah},
the sparser set of legal words permits a result for every fixed cap under
\eqref{input}.
\end{remark}

\section{A rational approximation from a failure}
Unmarked logarithms are natural. An upper bound $\mu(\alpha)\le M$ means that for
every $\beta>M$ only finitely many reduced $p/q$ with $q>0$ satisfy
$0<|\alpha-p/q|<q^{-\beta}$. Unique factorisation gives $\alpha\notin\mathbb Q$.
It suffices to consider $0\le p\le q$ for approximations close to $\alpha$.

\paragraph{Classical bounds.}
Rhin's estimate \cite{rhin}, as quoted verbatim by Waldschmidt \cite[p.~12-4]{wald}
and attributed there also to numerical computations of E.~Dubois and Ph.~Toffin, reads
$|b_0+b_1\log2+b_2\log3|\ge B^{-13.3}$ for rational integers $b_i$ with
$B=\max(|b_1|,|b_2|)\ge2$. Rozier and Terracol state the same estimate in a refereed
journal \cite[Proposition~6.3 and (22)]{rozier2026}, as $|\Lambda|\ge H^{-13.3}$ for
$H=\max(|u_1|,|u_2|)\ge2$ with the specialisation $|j\log2-q\log3|\ge j^{-13.3}$; that is
the form we use. With integer coefficients $(0,q,-p)$ it gives for $q\ge2$
\[
 |q\log 2-p\log 3|\ge q^{-13.3},\qquad
 |\alpha-p/q|\ge q^{-14.3}/\log 3.
\]
For sufficiently large $q$ the exponent $13.3$ can be replaced by $7.616$, giving
$M=8.616$. Fan, Queff\'elec and Queff\'elec \cite[p.~71, Theorem~2.1]{fqq} state that
our $\alpha$ is $\tau$-diophantine with $\tau=4.117$, that is $\|q\alpha\|\ge Cq^{-4.117}$
for a constant $C>0$, with $\|\cdot\|$ denoting distance to the nearest integer; division
by $q$ gives $M=5.117$. They attribute that exponent to Wu and Wang \cite{wuwang}, whose
subject is the irrationality measure of $\log3$, and the earlier value $7.616$ to Rhin
\cite[p.~160]{rhin}. We quote their theorem as stated for $\alpha$ and have not verified
the passage from a measure for $\log3$ to an exponent for $\alpha$; this row is used only
in the asymptotic ladder, never in an exception-free statement.

\paragraph{The exponent-three input.}
Take $(a_1,a_2)=(2,3)$ and $(h_1,h_2)=(q,-p)$ in Chudnovsky
\cite[Corollary~1.2]{chud}. The homogeneous lower bound
$|q\log 2-p\log 3|\gg_\varepsilon q^{-2-\varepsilon}$ gives $M=3$ after division
by $q\log 3$. Jha \cite{jha} states the corresponding bound for $1/\alpha$.
Inversion preserves the exponent since $p\asymp q$ near $\alpha$ and
$|1/\alpha-q/p|=q|\alpha-p/q|/(\alpha p)$.

\paragraph{The exponent-two input.}
We reserve the label
\begin{equation}\tag{A}\label{input}
 \mu(\log_3 2)=2
\end{equation}
for the strongest specialisation. Huang \cite[Section~4, p.~5, proof of Corollary~1.2,
immediately after (4.1)]{huang2026} deduces $\mu(\log p/\log q)=2$ for primes
$p<q$ from OpenAI's real curve-period theorem \cite{openai2026}. Take $(p,q)=(2,3)$.
The corollary itself concerns mean gaps \cite[Question~4.1]{llmt2023}.
We discuss the provenance of \eqref{input} under Reproducibility.

For a fixed block of $b$ parities, $T^b(x)=(3^dx+B)/2^b$ for integers $d,B$ determined by the
block. The coefficient $3^d$ is odd, so the block determines one residue class modulo $2^b$
whenever it occurs. For context on the residue and repetition questions see
\cite{hikawa2026,winkler2026,dejesus2026}. Here we count overlapping blocks inside one trajectory.

\begin{lemma}\label{segment}
Let $m\in\mathcal F_K$ and let $t$ be the smaller of $\tau$ and the first time a state repeats,
that time being infinite if no state repeats. Then $n_0,\ldots,n_{t-1}$ are distinct and
\begin{equation}\label{states}
 m\le n_i\le K\bigl(m+(i+1)/4\bigr)\qquad (0\le i<t).
\end{equation}
Moreover there is a reduced $p/q$ with $1\le q\le t$ such that
\begin{equation}\label{approx}
 0<\alpha-p/q<\frac{1}{4m\log 3}.
\end{equation}
\end{lemma}

\begin{proof}
Set $y_i=4n_i+1$. Either branch gives $y_{i+1}=(\rho_{i+1}/\rho_i)(y_i+1)$: at an even input
$\rho_{i+1}=\rho_i/2$ and $y_{i+1}=2n_i+1$, while at an odd input $\rho_{i+1}=3\rho_i/2$ and
$y_{i+1}=6n_i+3$. Induction then gives
\begin{equation}\label{shifted}
 y_i=\rho_i\Bigl(4m+1+\sum_{u<i}\rho_u^{-1}\Bigr),
\end{equation}
and since $1\le\rho_u\le K$ for $u<i$ this proves \eqref{states}. Among affine observables
$y(n)=\beta n+\gamma$ the even update is $(y+\gamma)/2$ and the odd update is
$3\bigl(y+(\beta-\gamma)/3\bigr)/2$; the branch multipliers are always $1/2$ and $3/2$, and the two
\emph{additive corrections} agree exactly when $\beta=4\gamma$. That is why $y=4n+1$ appears.

If $t=\tau$ take $a=0$, allowing a tie; otherwise choose $a<t$ with $n_a=n_t$. In each case
$y_t\ge y_a$ and $\rho_t/\rho_a<1$: at a repeat the latter follows because $y_i/\rho_i$ is
strictly increasing by \eqref{shifted}. Let $\ell=t-a$ and reduce $(d_t-d_a)/\ell$ to $p/q$.
Multiplying the one-step identities along the segment gives
\[
 0<\ell(\alpha-p/q)\log 3=\log(\rho_a/\rho_t)
 =\log(y_a/y_t)+\sum_{u=a}^{t-1}\log(1+1/y_u)<\ell/(4m),
\]
using $y_u\ge4m+1$. Division by $\ell\log3$ proves \eqref{approx}. When a repeat comes first the
approximation is supplied by a single lap. Neither minimality of the failure nor distinctness all
the way to $\tau$ is needed.
\end{proof}

\section{Parity blocks in a coefficient corridor}
For this section take
\begin{equation}\label{range}
 3\le K<6,\qquad\text{equivalently}\qquad 0\le w<\min(\alpha,2\delta).
\end{equation}
Set $\theta_i=\ceil{i\alpha}-i\alpha=\{i\delta\}$, where $\{u\}$ is the fractional part.
For $i<t$,
\[
 d_i=\ceil{i\alpha}+e_i,\qquad \rho_i=3^{\theta_i+e_i},\qquad e_i\in\{0,1\},
\]
because $1\le\rho_i\le K<9$. The lift $e_i=1$ is available only at an \emph{eligible} index, meaning
$\theta_i\le w$.

\begin{lemma}\label{block}
Assume $1\le\rho_i\le K$ for $0\le i<t$. Let $1\le b<t$ and $N=t-b$. Suppose the $N$ parity blocks of length $b$ beginning at
$0\le i<N$ are distinct. For the $b+1$ indices from $i$ to $i+b$ let $E_i$ count eligible indices
and $P_i$ count pairs of consecutive eligible indices. Then
\begin{equation}\label{entropy}
 \log_2 N\le\log_2\bigl(4(b+1)\bigr)+\frac1N\sum_{i=0}^{N-1}(E_i-cP_i).
\end{equation}
\end{lemma}

\begin{proof}
From an eligible phase the next step adds $\delta$ without wrapping, since $w<1-\delta$. A pair
begins precisely at $\theta\le w-\delta$. For $w<\delta$ there are no pairs, and
for $w=\delta$ only phase zero can begin one. No three eligible indices are consecutive, since
$w<2\delta$. On a pair, $\ceil{(u+1)\alpha}-\ceil{u\alpha}=1$, so the lift pattern $01$ would
increase $d$ by two and is impossible; each disjoint pair therefore permits three choices rather
than four.

Partition the circle of starting phases at the preimages of $0$ and $w$ under translations by
$r\delta$ for $0\le r\le b$, keeping every cut point as a singleton. There are at most
$D=4(b+1)$ cells. Throughout a cell the eligibility pattern and all baseline differences are
fixed, since $\ceil{(i+r)\alpha}-\ceil{i\alpha}=\ceil{r\alpha-\theta_i}$. Adding the $b+1$ lifts
therefore determines all $b$ successive increments of $d$, hence the parity word. A cell
containing start $i$ can describe at most
\[
 2^{E_i-2P_i}3^{P_i}=2^{f_i},\qquad f_i=E_i-cP_i
\]
different words. As $f_i$ is constant within a cell, distinctness gives
$\sum_{i<N}2^{-f_i}\le D$, and convexity of $u\mapsto2^{-u}$ yields \eqref{entropy}.
\end{proof}

\paragraph{Exact word count.}
Lemma~\ref{block} is an inequality, adapted to a finite length and to overlapping blocks. On
\eqref{range} we can also count the words exactly without an approximation hypothesis.

For $b\ge1$ let $W_b(K)$ be the set of binary words of length $b$ with $1\le3^{d_i}/2^i\le K$ at
every date $0\le i\le b$, where $d_i$ counts the ones among the first $i$ letters. Let $E$ and
$P$ count the eligible dates and the consecutive eligible pairs among $0,\ldots,b$. Then
\begin{equation}\label{wordcount}
 |W_b(K)|=
 \begin{cases}
  2^{E-1},&3\le K<9/2,\\
  2^{E-2P}3^{P-1},&9/2\le K<6,
 \end{cases}
 \qquad
 \lim_{b\to\infty}\frac{\log_2|W_b(K)|}{b}=h(K).
\end{equation}
The same limiting rate holds for the union $U_b(K)$ of words satisfying
$1\le r\,3^{d_i}/2^i\le K$ at all those dates for some $r\in[1,K]$.

To see \eqref{wordcount}, write $B_i=\ceil{(i+1)\alpha}-\ceil{i\alpha}$, so that the next letter is
$B_i+e_{i+1}-e_i$ and lies in $\{0,1\}$. If $B_i=0$ then $\theta_i\ge\alpha>w$, so $e_i=0$ and the
only excluded transition $10$ cannot occur; every available next lift is permitted. If $B_i=1$ the
sole excluded transition is $01$, and then $\theta_{i+1}=\theta_i+\delta$, so an eligible successor
forces an eligible predecessor. Thus all restrictions lie inside runs of eligible
dates, whose lengths are at most two. A free singleton admits either lift and a free pair admits
$00$, $10$ or $11$. The initial lift is always fixed at $e_0=0$.

If $w<\delta$ every eligible date is isolated, giving $2^{E-1}$ choices. If $w\ge\delta$,
dates $0,1$ form the initial pair, forced to $00$. This leaves $E-2P$ free singletons and
$P-1$ free pairs. In particular, at $K=9/2$ the only pair begins at zero, so $P=1$ and
$|W_b|=2^{E-2}$. Different lift sequences give different words because prefix counts
recover each $e_i$. Equidistribution gives $E/b\to w$ and $P/b\to(w-\delta)_+$,
which proves \eqref{wordcount}.

For the union, take $\gamma=\log_3 r$ and use $\ceil{i\alpha-\gamma}$ as baseline, with phase
$\{\gamma+i\delta\}$. The cell bound of Lemma~\ref{block} gives at most $4(b+1)$ cells and at most
$2^{E-cP}$ words in each, with $E$ and $P$ counted at its starting phase. The frequency estimate of
Proposition~\ref{seed} is uniform in that phase: for a convergent denominator $v$ the error for an
interval among $b$ points is at most $3/v+v/b$, so letting $b\to\infty$ and then $v\to\infty$ gives
the same limits for every phase. Hence $|U_b(K)|\le4(b+1)2^{bh(K)+o(b)}$, while
$W_b(K)\subseteq U_b(K)$ gives the matching lower bound.

The count concerns allowable words. It makes no assertion that a single trajectory realises
this rate. At $K=23/4$ the eligible fraction is about $0.5922$, but the pair restriction
lowers the rate below $1/2$. This allows a block length of about $\beta\log_2 t$ with
$\beta>2$ and $\beta h(K)<1$.

\section{A lower bound for the seed}\label{sec:seed}
\begin{proposition}\label{seed}
Assume the hypotheses of Lemma~\ref{segment}. For each row below, $t\ge2^{262144}$ implies
$m>2t^\beta$. The last column is the counting rate used in the proof.
\begin{center}
\begin{tabular}{@{}ccc@{}}
\toprule
$K$ & $\beta$ & $H$\\
\midrule
$11/2$ & $2.10$  & $0.4761$\\
$23/4$ & $2.001$ & $0.49968$\\
\bottomrule
\end{tabular}
\end{center}
\end{proposition}

\begin{proof}
Let $s=\log_2 t$, $b=\ceil{\beta s}+4$ and $N=t-b$, and suppose $m\le2t^\beta$. By
\eqref{states} all $t$ inputs are below $16t^\beta\le2^b$. Equal parity blocks of length $b$
force equal starting residues modulo $2^b$ and hence equal states, which supplies the
distinctness required by Lemma~\ref{block}.

For $v=50508$ and $u=31867$ we have $\gcd(u,v)=1$ and $|\alpha-u/v|<1/v^2$. At each fixed offset
the $N$ phases are consecutive points of a rotation by $\delta$. In each full group of $v$ starts
replace the rotation step by $1-u/v$, keeping the first point; each phase then moves by less than
$1/v$ in circular distance, and the new points form a translated grid of mesh $1/v$. Enlarging or
shrinking an interval at both ends and allowing one grid point for rounding bounds the frequency
error by $3/v$, while the incomplete group adds at most $v/N$. Since $N\ge t/2$ the total error is
below $\eta=0.00006$.

Applying this to the $b+1$ eligibility intervals and the $b$ pair intervals gives, with means over
starts,
\[
 \mean(E_i-cP_i)\le(b+1)(w+\eta)-cb(w-\delta-\eta)<1+Hb,
\]
since $w-c(w-\delta)+(1+c)\eta$ is below $0.476004$ and $0.499673$ respectively; in either row
$\beta H\le0.99986$. For $s\ge262144$ we have $b\le\beta s+5\le t/2$ and $4(b+1)\le9s$, and
inserting these into \eqref{entropy} gives
\[
 s-1\le\log_2 N<\log_2 s+8+0.99986\,s .
\]
But $0.00014s-\log_2 s-9$ equals $9.70016$ at $s=262144$ and increases thereafter.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
For $K<3$ use $\mathcal F_K\subseteq\mathcal F_3$ and $h(3)=0$.
For $3\le K<6$ choose $\beta>M$ with $\beta h(K)<1$.
We claim $m>2t^\beta$ for all sufficiently large $t$.
Otherwise take $s=\log_2t$, $b=\ceil{\beta s}+4$ and $N=t-b$ as in
Proposition~\ref{seed}. The same distinctness argument gives $N$ different blocks
in $U_b(K)$, each with starting coefficient $r=\rho_i$. Hence
\[
 s-1\le\log_2 N\le\log_2 |U_b(K)|
       = b h(K)+o(b)=\beta h(K)s+o(s).
\]
This contradicts $\beta h(K)<1$ for sufficiently large $s$.

If $\mathcal F_K$ were infinite we could take $m\to\infty$. By \eqref{approx} the
reduced denominators would tend to infinity, since fractions in $[0,1]$ with bounded
denominator form a finite set disjoint from $\alpha$. Thus $t\ge q\to\infty$, and eventually
\[
 0<\alpha-p/q<(8\log 3)^{-1}t^{-\beta}<q^{-\beta},
\]
contrary to $\mu(\alpha)\le M$.

For a nontrivial cycle start at its minimum $m$. The shifted identity \eqref{shifted} gives a
multiplier below one over a full lap, so a crossing occurs by then and fails. Since
$\rho_i\le n_i/m$, the ratio of extreme states supplies the required cap. Distinct cycles have
distinct minima, and the cycle containing $1$ adds at most one.
\end{proof}

\begin{proposition}[scope of the cap]\label{scope}
For $M\ge2$ the strict condition $Mh(K)<1$ on $1\le K<6$ is equivalent to
$K<K_M$, where
\[
 K_M=3^{1+w_M},\qquad
 w_M=\begin{cases}
  1/M, & 1/M\le\delta,\\[2pt]
  (1/M-c\delta)/(1-c), & 1/M>\delta.
 \end{cases}
\]
In particular $K_3=3^{4/3}$ and $K_2=K^\star=5.7544603800\ldots$.
\end{proposition}

\begin{proof}
For $K<3$ we have $h(K)=0$ and the finiteness conclusion follows by inclusion at $3$.
On $3\le K\le9/2$ the rate is $w$. At equality the one forced pair has zero limiting
frequency. For $9/2<K<6$ the rate is $(1-c)w+c\delta$. The two pieces agree at $w=\delta$ and have positive slopes. Solving $h(K)=1/M$ on the appropriate piece
yields the formula. Its largest root, at $M=2$, has $w_2=0.5928961385\ldots$ and $K_2<6$.
\end{proof}

The cap $23/4$ is about $0.00446$ below $K_2$. Each threshold marks the limit of
this comparison. No conclusion at equality or above follows from the stated bound on $\mu$.

For the exception-free statements of Section~\ref{sec:empty} the same comparison is run
with explicit parameters. Write $s=\log_2 t$ and suppose $m<At^R$. Choose
$b=\ceil{Rs}+J$ with $K(A+1/4)<2^J$, so that $n_i<2^b$ for $i<t$. For $s\ge S$ the
row below gives $N=t-b\ge t/2$ and $4(b+1)\le Ds$; taking coprime $u,v$ with
$|\alpha-u/v|<v^{-2}$, a grid of step $1-u/v$, aligned at the first phase of
each group of $v$ dates, differs from the orbit by less than $1/v$ at each date, so among any $W$ consecutive dates at most $W(w+3/v)+v$ are
eligible, the last term covering the incomplete group. The $N$ windows span $N+b$
dates and count each date at most $b+1$ times, so
\[
 \frac1N\sum_{i<N}E_i\le\frac{b+1}{N}\Bigl[(N+b)\Bigl(w+\frac3v\Bigr)+v\Bigr]
   \le(b+1)\Bigl(w+\frac3v+\frac{b+v}{N}\Bigr),
\]
using $w+3/v\le1$. If $w+3/v+(RS+1+J+v)/2^{S-1}<H$ then \eqref{entropy} forces
$s-1\le\log_2(Ds)+H(Rs+J+2)<s-1$, a contradiction; it suffices to check this at $S$
together with $1/(S\log 2)+HR<1$. Each row passes both tests, so $t<2^S$.
\begin{table}[htbp]\centering
\caption{Certified cutoff exponents: each row gives $t<2^S$ for its cap.}
\label{tab:cutoff}
\begin{tabular}{@{}lrrrrrl@{}}
\toprule
$K$ & $S$ & $J$ & $D$ & $H$ & $u/v$ & Input\\
\midrule
$16/5$ & $100$ & $1$ & $58$ & $0.0589$ & $31867/50508$ & Rhin\\
$6479/2000$ & $110000$ & $1$ & $58$ & $0.069913$ & $10590737/16785921$ & Rhin\\
$10/3$ & $4096$ & $1$ & $58$ & $0.0995$ & $665/1054$ & \eqref{P}\\
$37/10$ & $40960$ & $4$ & $22$ & $0.19091$ & $190537/301994$ & \eqref{E}\\
\bottomrule
\end{tabular}
\end{table}

\section{Exception-free caps}\label{sec:empty}
To eliminate all exceptions for narrow corridors we alternate two bounds.
A count of parity blocks normalised by their minimum turns a seed bound into
a length bound. A Farey bracket, following Eliahou's method for cycle lengths
\cite{eliahou1993}, turns that length bound back into a seed bound. We certify
each bracket anew.

\begin{proposition}[blocks counted by their minimum]\label{mincount}
Let $3\le K<9/2$, so $w<\delta$. Let $U_b(K)$ be the set of binary words of length
$b$ whose prefix coefficients, including the empty prefix, lie in $[1,K]$ after
scaling by one positive number, equivalently whose largest and smallest prefix
coefficients have ratio at most $K$. For $j\in\mathbb Z$ put
$e(j)=\mathbf 1_{\{\{j\delta\}\le w\}}$. Then
\begin{equation}\label{mineq}
 |U_b(K)|=\sum_{i=0}^{b}2^{\,\sum_{j=-i}^{\,b-i}e(j)\;-\;1}.
\end{equation}
\end{proposition}

\begin{proof}
No two dates carry equal coefficients, since $2^r=3^s$ forces $r=s=0$. Let $i$ be the
unique date of minimum coefficient, renumber it as date zero and scale that
coefficient to one. Relative to it the coefficient at $j$ is $3^{D_j}2^{-j}$ with
$D_j=\ceil{j\alpha}+\ell_j$ and $\ell_j\in\{0,1\}$, the logarithm being
$\theta_j+\ell_j$ with $\theta_j=\{j\delta\}$. Thus $\ell_j=1$ requires $e(j)=1$,
and $\ell_0=0$ because date zero is the minimum. Since $w<\delta$ there are no two
consecutive eligible dates. If $j$ is eligible then $\theta_{j-1}\ge\alpha$: otherwise
$\theta_j=\theta_{j-1}+\delta$ would force $\theta_{j-1}\le w-\delta<0$. The increment
rule $\ceil{(j+1)\alpha}-\ceil{j\alpha}+\ell_{j+1}-\ell_j\in\{0,1\}$ therefore never
binds at an eligible date, so each eligible lift away from zero is free, and
conversely every such choice leaves date zero the minimum because $\theta_j>0$ for
$j\ne0$. The word determines its own minimum and all its lifts, so the correspondence
is a bijection and \eqref{mineq} follows. \end{proof}

\begin{lemma}[length from blocks]\label{lenblocks}
If every input before $t$ is below $2^b$, then $t\le b+|U_b(K)|$.
\end{lemma}

\begin{proof}
From \eqref{eq:affine}, $2^bT^b(x)=3^dx+C$ with $C$ fixed by the word and $3^d$ odd,
so a length-$b$ block fixes the starting residue modulo $2^b$, hence the starting
state once it is below $2^b$; the correspondence between parity words and residues is
classical \cite[Theorem~1, p.~43]{everett1977}. For $b<t$ the $N=t-b$ blocks beginning before $N$ are
therefore distinct members of $U_b(K)$, giving $t-b\le|U_b(K)|$. For $t\le b$ the
inequality is trivial. \end{proof}

\begin{lemma}[Farey ceiling]\label{farey}
Let $a/d<\alpha<c/e$ with $cd-ae=1$, $d,e>0$ and $d+e>T$. If a failure has $t\le T$
then its fraction satisfies $p/q\le a/d$, and consequently
\[
 m<\frac{1}{4\bigl(\log 2-(a/d)\log 3\bigr)} .
\]
\end{lemma}

\begin{proof}
A fraction strictly inside $(a/d,c/e)$ has denominator at least $d+e$, because
$q=e(pd-aq)+d(cq-pe)$ with both bracketed integers at least one. As $q\le t\le T<d+e$
and $p/q<\alpha<c/e$, we get $p/q\le a/d$. Substituting into \eqref{approx} and
clearing $q\log 3$ gives the display. \end{proof}

The mediant property used in this proof is classical, and its use with continued-fraction
approximations to $\log_23$ to bound Collatz cycles goes back to Eliahou
\cite{eliahou1993}; we claim no novelty for Lemma~\ref{farey} itself. What is used here
is its iteration against the exact count of Proposition~\ref{mincount}, with the bracket
recertified at each new length bound.

Lemmas~\ref{lenblocks} and \ref{farey} descend together, and each step is certified
on its own. Given an integer bound $t\le T$, certify a bracket $a/d<\alpha<c/e$ as in
Lemma~\ref{farey}: positive denominators, determinant $cd-ae=1$ and $d+e>T$. For its
lower endpoint compute a positive rational lower bound $g$ for $\log2-(a/d)\log3$,
so that $m\le\sigma(T)=\floor{1/(4g)}$, the \emph{certified seed ceiling} at $T$.
Choose any positive integer $b$ with $K(\sigma(T)+T/4)<2^b$;
by \eqref{states} every input before $t$ is then below $2^b$, and Lemma~\ref{lenblocks}
replaces $T$ by $b+|U_b(K)|$. Iterating while the bound strictly decreases leaves a
bounded length, after which finitely many seeds remain. Every item in this
list---the two endpoints and their determinant, the enclosure of the gap, the integer
$\sigma(T)$, the inequality $K(\sigma(T)+T/4)<2^b$, the exact count $|U_b(K)|$ and the strict decrease
of the bound---is verified separately in exact integer arithmetic at every step, at a
precision raised until each comparison is decided. \emph{At no point is the size of the
Farey gap estimated uniformly in $T$.}

For comparison, take $d\le T$ and write $\Delta=\log2-(a/d)\log3$.
Under a bound $\Delta\gg d^{-R}$, choosing $\Delta/2\le g\le\Delta$ gives
$\sigma(T)=O(T^R)$. Such an enclosure can be obtained by raising the
precision, since $\Delta>0$. With the least admissible $b$ and $R\ge1$
this gives $b\le R\log_2 T+O(1)$. In the range $3\le K<9/2$, the count
in Section~3 then gives $b+|U_b(K)|\le T^{Rw+o(1)}$, which guarantees
contraction for sufficiently large $T$ when $Rw<1$.

An earlier draft used the unsupported estimate $\sigma(T)=O(T^2)$.
The stronger pointwise shortcut $\sigma(T)\le T^2$ fails at $T=380994$,
where the certified ceiling is $1170383238475$ and $T^2=145156428036$.
At $K=3.70$ the shortcut would give $b=39$ in place of the required $42$.
This example refutes the pointwise shortcut alone. The verification below
uses the computed ceiling at every step.

\begin{theorem}[Theorem~\ref{headline}, restated]\label{empty}
$\mathcal F_{6479/2000}=\varnothing$ at the exact cap $3.2395$, and hence
$\mathcal F_K=\varnothing$ for every $K\le 6479/2000$, including $K=16/5$ and
$K=63/20$. There is no nontrivial positive cycle of $T$ whose largest and smallest
states have ratio at most $3.2395$.
\end{theorem}

\begin{proof}
By Lemma~\ref{segment}, $1/2<p/q<\alpha$, since $m\ge2$ and
$2\log2-\log3>1/4$. Thus $p\ge2$ and $q-p\ge1$. Rhin's explicit bound
\cite{rhin}, as quoted by Waldschmidt \cite{wald}, gives
$q^{-13.3}\le q\log2-p\log3<q/(4m)$, so $m<q^{14.3}/4\le t^{14.3}/4$.
Comparisons of this shape have been made before: \cite[\S7.1, (28)--(29)]{rstation87}
derives $C^{j}(n)<n$ for $n>600j^{14.3}$ from the same estimate in the form quoted by
Lagarias \cite{lagarias1985}, and retains $900N^{14.3}$ for a whole horizon. The constant
here is smaller only because Rhin's bound is applied directly; the derivation above does
not depend on either reference.
Section~\ref{sec:seed} with $(A,R)=(1/4,14.3)$ and the row of
Table~\ref{tab:cutoff} for this cap gives $t<2^{110000}$. The descent above, run from
that bound with the least admissible block length at each step, produces the lengths
$219999$, $30798$, $4337$, $628$, $104$, $24$, $13$, $10$, $8$ and reaches $t\le18$,
the next step returning $18$ again. Any larger admissible $b$ certifies a valid bound
too, and advances the descent whenever $b+|U_b(K)|<T$ still holds, so the schedule is
not unique; the lengths listed are the least admissible ones. At $t\le18$ the certified bracket is
$5/8<\alpha<7/11$, of determinant $7\cdot8-5\cdot11=1$ with $8+11=19>18$, so
Lemma~\ref{farey} gives $m\le38$. Of the $37$ seeds $2\le m\le38$, thirty-two descend
at their first crossing and five exceed the cap strictly beforehand; every case
resolves within six steps and none fails. \end{proof}

The estimate \eqref{P} used in Theorem~\ref{empty103} is Appendix~C of
\cite{lyapunov2026}: for integers $L,u$ with $u\ge2$ and $\Lambda=L\log2-u\log3>0$,
\begin{equation}\tag{P}\label{P}
 \Lambda>u^{-9}.
\end{equation}
The proof in \cite[Appendix~C]{lyapunov2026} uses a Salikhov-type
rational integral for $u\ge2^{102}$, following
\cite{salikhov2007,bls2018}, and continued fractions for smaller $u$.
We treat \eqref{P} as an explicit hypothesis from an unrefereed preprint.
The numerical checks are described under Reproducibility.

\begin{theorem}[conditional on \eqref{P}]\label{empty103}
Assume \eqref{P}. Then $\mathcal F_{10/3}=\varnothing$ at the exact cap $10/3$, and hence
$\mathcal F_K=\varnothing$ for every $K\le10/3$. The conclusion includes the cap of Theorem~\ref{empty}.
\end{theorem}

\begin{proof}
By \eqref{P} with $u=p\ge2$, a failure has $\Lambda=q\log2-p\log3>p^{-9}$, while
Lemma~\ref{segment} gives $\Lambda=q\log3\,(\alpha-p/q)<q/(4m)$. Hence
$4m<qp^{9}<q^{10}\le t^{10}$, so $m<t^{10}/4$ and $(A,R)=(1/4,10)$.
Since $w(10/3)=\log_3(10/9)=0.0959032742\ldots$, we have $Rw=0.9590\ldots<1$; equivalently
$10/3$ lies below the threshold $K_{10}=3^{11/10}=3.3483695221\ldots$ of
Proposition~\ref{scope}, by $0.45\%$. Section~\ref{sec:seed} with these parameters and the
$K=10/3$ row of Table~\ref{tab:cutoff} gives $t<2^{4096}$. The descent of
Section~\ref{sec:empty}, run from that bound, produces the lengths
$8191$, $1602$, $328$, $78$, $25$, $13$, $10$, $8$ and reaches $t\le18$, where the
certified bracket $5/8<\alpha<7/11$ again gives $m\le38$. The same $37$ seeds give $32$
descents and $5$ exits strictly above the cap, within six steps, and none fails.
No boundary case arises at the closed endpoint: $\rho_i=10/3$ would force
$3^{d_i+1}=10\cdot2^{i}$, impossible because $5$ divides only the right side. \end{proof}

\begin{theorem}[conditional on \eqref{E}]\label{emptyE}
Assume \eqref{E}. Then $\mathcal F_{37/10}=\varnothing$ at the exact cap $3.70$.
\end{theorem}

\begin{proof}
Since $\exp(4.235\cdot0.46057)<8$ and $p<q\le t$, \eqref{E} gives $m<2t^{5.235}$.
Section~\ref{sec:seed} with $(A,R)=(2,5.235)$ and the $K=37/10$ row of
Table~\ref{tab:cutoff} gives $t<2^{40960}$, and the same descent, run with the
repository certificate, produces the lengths $81920$, $31311$, $11985$, $4607$,
$1788$, $706$, $287$, $128$, $63$, $35$, $22$, $16$, $13$ and reaches $t\le77$. There
the certified bracket is $41/65<\alpha<12/19$, of determinant one with $65+19=84>77$,
giving $m\le1417$. Among those $1416$ seeds there are $1277$ descents and $139$
earlier exits, all within fifteen steps, and none fails. \end{proof}

The hypothesis is the explicit homogeneous bound of Sadeghi, Ma and
Pasumarthi \cite{smp1}, stated there for all integers $K\ge2$ and $L\ge1$ as
\begin{equation}\tag{E}\label{E}
 |q\log 2-p\log 3|>\exp\bigl\{-4.235\,(0.46057+\log p)\bigr\},
 \qquad p\ge2,\ q-p\ge1 .
\end{equation}

The companion paper of Sadeghi, Ma and Pasumarthi
\cite[Theorem~4.1 and Remark~4.2]{smp2} formalises a different result
in Lean, for a terminal regime above $K\approx2.44\cdot10^{27}$. It records
that the contour estimates behind \eqref{E} are unformalised.
The AI-authored preprint \cite[Theorem~1.6]{aixiv2026} reports
$|k\log2-m\log3|\ge\log(4/3)\,m^{-4.054323765}$ for all integers $k$ and
$m\ge1$. This would imply \eqref{E} since
$\log(4/3)>\exp(-4.235\cdot0.46057)$ and $4.054323765<4.235$.
Theorem~\ref{emptyE} assumes only \eqref{E}. We do not verify either
external estimate here.

\section{The partial map of Yolcu, Aaronson and Heule}\label{sec:yah}
This section is an application of the same counting method to a different map and is independent
of Theorem~\ref{main}. Consider the partial map of \cite[Eq.~(10)]{yah}: from $n_0=n\ge8$ take a
fall $F(x)=3x/4$ for $4\mid x$ or a rise $R(x)=(9x+1)/8$ for $x\equiv7\pmod 8$, and otherwise
stop. Write $r_i$ for the rise count in $i$ branches and $A_i=3^{i+r_i}/2^{2i+r_i}$. A failure of
length $j$ has $A_i>1$ for $0<i<j$, $A_j<1$ and $n_j\ge n$; its final output may be terminal.

\begin{theorem}\label{yahthm}
Assume \eqref{input}. Every sufficiently long failure has $n<j^{1.475}$ and
\[
 \#\{0\le i<j:A_i\le j^{1.64}\}=O\bigl(j^{0.999915}\bigr).
\]
Consequently every fixed upper cap on the preceding $A_i$ leaves only finitely many failing seeds.
\end{theorem}

\begin{proof}
The branch images are disjoint modulo $3$ and each branch is injective, so a repeat before $j$
would pull back to a return to $n$, impossible since $n_i\ge A_in>n$ for $0<i<j$.

Let $N(Y)$ count inputs $n_i<Y$ with $0\le i<j$ and put
$\HH(p)=-p\log_2p-(1-p)\log_2(1-p)$. Set
\[
 \theta=\frac{\log(4/3)}{\log(3/2)},\qquad
 b=\ceil{\frac{\log_2Y+1}{2+\theta}},\qquad
 \frac{\HH(\theta)}{2+\theta}<0.321 .
\]
Discard at most $b$ final starts. In a block of $b$ branches with $a\le\theta b-1$ rises the
multiplier $(3/4)^b(3/2)^a$ is at most $2/3$ and the additive term is at most
$(9/8)^b-1=o(Y)$, so for large $Y$ these distinct endpoints are below $0.7Y$. Otherwise
$2^{2b+a}>Y$, so each word fixes at most one start below $Y$ through its odd affine numerator
coefficient; each such word has weight $\theta^a(1-\theta)^{b-a}\ge(1-\theta)2^{-b\HH(\theta)}/\theta$
and all weights sum to one. Thus $N(Y)\le N(0.7Y)+O(Y^{0.321})$, and iterating down to a fixed
threshold, where distinctness suffices, gives $N(Y)=O(Y^{0.321})$ uniformly in the word.

Write $k=2j+r_j$ and $d=j+r_j$. By \eqref{input}, after absorbing finitely many exceptions and
reducing $d/k$ if needed, $|\alpha-d/k|\gg k^{-2.001}$. Since $k\le3j$, the failure condition
gives
\[
 j^{-1.001}\ll k(\alpha-d/k)\log3=-\log A_j
 \le\sum_{i<j}\frac1{9n_i}\ll n^{-0.679},
\]
each rise contributing a factor $1+1/(9n_i)$ beyond its multiplier, and the last estimate summing
$N(2^{r+1}n)/(2^rn)$ over $r\ge0$. Hence $n\ll j^{1.001/0.679}$, which gives the first assertion.
Each rise adds $1/(9A_i)\le1/9$ to the normalised state $n_i/A_i$, so $n_i\le A_i(n+j/9)$ and
\[
 \#\{i<j:A_i\le j^{1.64}\}\le N\bigl(2j^{1.64}(n+j/9)\bigr)
 =O\bigl(j^{0.321(1.64+1.475)}\bigr)=o(j).
\]
A fixed cap would place all $j$ inputs in this set for large $j$. At each remaining length there
are finitely many branch words, and a contracting word $n\mapsto An+B$ can fail only for
$n\le B/(1-A)$.
\end{proof}

\section{What is left open}\label{sec:open}
The finiteness argument requires an actual crossing: an orbit with no crossing supplies no
endpoint for Lemma~\ref{segment}. We record the distinction explicitly.

\begin{proposition}\label{escape}
Let $R(b)$ be the least positive seed with $\rho_i>1$ for every $1\le i\le b$. There is no
divergent positive shortcut orbit if and only if $R(b)\to\infty$. This does not require
\eqref{input}.
\end{proposition}

\begin{proof}
A seed with all positive-time coefficients above one cannot repeat, since each lap of a repeated
loop has multiplier below one and repetition would eventually force a crossing; distinct positive
integers tend to infinity.

Conversely, a divergent orbit has distinct states. Let $Y\ge2$ and $b=\ceil{\log_2Y}$. For each
input below $Y$ look ahead $b$ steps. With at most $0.6b$ odd inputs the endpoint is bounded by
$Y(3^{0.6}/2)^b+(3/2)^b=O(Y^{0.96})$, using the all-odd word for the largest additive term, and
these endpoints are distinct. With more odd inputs the number of words is at most
$2^{b\HH(0.6)}$ by the same weighting, each fitting at most one start below $Y$, and
$\HH(0.6)<0.971$. Thus there are $O(Y^{0.98})$ visits below $Y$, and summing over dyadic intervals
gives $\sum_i1/n_i<\infty$. Now
\[
 n_j=m\rho_j\prod_{\substack{i<j\\ n_i\ \mathrm{odd}}}\Bigl(1+\frac1{3n_i}\Bigr),
\]
so the product stays bounded and $\rho_j\to\infty$. Restart at a minimum of $\rho_j$; different
times have different coefficients by unique factorisation, so every subsequent relative
coefficient exceeds one.

The defining seed sets for $R(b)$ are nested and nonempty, since $2^{b+1}-1$ works, and their
integer minima are nondecreasing. If bounded they stabilise and yield a seed with no crossing.
\end{proof}

For the partial map let $G(b)$ be the least $n\ge8$ with $b$ legal branches and $A_i>1$ for
$1\le i\le b$. Arbitrarily long all-rise words exist, by taking $n=8^{b+1}-1$. On a divergent
legal path the occupation estimate in Theorem~\ref{yahthm} applies to each finite prefix by
distinctness alone, so $\sum_i1/n_i<\infty$ and $A_i\to\infty$; restarting at a minimum on a
sufficiently late tail shows that $G(b)\to\infty$ would exclude escape. The stronger bound
$G(j-1)\ge j^{1.475}$ eventually would also leave only finitely many failures under
\eqref{input}. Neither growth bound is proved here.

Finally, finiteness for each fixed corridor separately would not by itself give global finiteness:
a sequence of exceptions might require increasingly wide corridors.

\paragraph{Relation to the literature.}
Eliahou \cite{eliahou1993} used the mediant property of Lemma~\ref{farey}
to bound cycle lengths. Fern\'andez and Ib\'a\~nez \cite{fernandez2026}
study extremal words at fixed length and density. Proposition~\ref{mincount}
counts all admissible blocks by the position of the minimum. Section~\ref{sec:empty}
iterates this count with a new Farey bracket at each stage. We make no claim of
priority for the individual ingredients or their combination.

For the same shortcut map, \cite[\S2]{lyapunov2026} reports that in a
nontrivial positive cycle of minimum $X$ and least period $L$, more than
$L/10000$ states exceed $(10/3)X$. That proof invokes Ba\v{r}ina's
verification of convergence below $2^{71}$ \cite{barina2025} to ensure
$X\ge2^{68}$. The same preprint gives a positive occupation fraction
above $KX$ for each fixed $K<3.849$ and sufficiently large $X$.
Theorem~\ref{headline} gives the weaker ratio $3.2395$. Under \eqref{P}
from the same preprint, Theorem~\ref{empty103} recovers the ratio $10/3$
without using a verified range of starting values. The occupation
estimate is a stronger conclusion.

The preprint \cite{rstation223} reports agreement of the first exits
from $[x,9x/2]$ and $[1,9/2]$ in date and direction for every $x\ge2$
through $217\,976\,794\,617$ shortcut steps. For $2\le x<2^{100}$ it
gives the sharp exit bound of $164$ steps. The author's earlier work
\cite{dejesus2612} considers least realizers and first exits in multiplier
corridors. Here the question concerns downward coefficient crossings at
arbitrary finite times under a narrower cap. Our proof obtains a length
bound from the arithmetic and counting estimates and then eliminates the
remaining candidates by the descent in Section~\ref{sec:empty}.

\section*{Reproducibility}\label{sec:provenance}
The verification archive accompanying this note
(\href{https://doi.org/10.5281/zenodo.25736489}{\texttt{doi:10.5281/zenodo.25736489}})
contains the programs and expected transcripts. Run \texttt{make check-all}
in the extracted verification directory with Python~3.9 or later, GNU Make, Bash and \texttt{diff}.
The checks require no network connection or access to the author's repository.

The program \texttt{check\_corridors.py} checks the rows of
Table~\ref{tab:cutoff} under their stated inputs. It verifies the rational
bracket, gap enclosure, seed ceiling, block inequality and word count at
each step. Only strict decreases advance the descent. The program replays
the remaining seeds and stops with an error if any case is unresolved
after twenty-five steps. The tests include the case $T=380994$ and repeat
all three certificates with Python optimisation enabled.

For \eqref{P}, \texttt{check\_appendix\_c.py} checks the valuation table,
selected partial fractions at $m=1,3,5$, and the numerical bounds in the
analytic argument of \cite[Appendix~C]{lyapunov2026}. It also checks
$59$ consecutive denominator intervals covering $2\le u<2^{102}$.
For each pair of fractions $p/q,p'/q'$ with $q<q'$, it verifies that
they strictly bracket $\theta=\log_2 3$, that $|pq'-p'q|=1$, and that
$q^9>2q'$ and $|p-q\theta|>2/q^9$.

Indeed, if $q\le u<q'$, the determinant excludes $L/u$ from the open
interval between the fractions. Equality with $p'/q'$ is impossible.
At $L/u=p/q$ one has $|L-u\theta|\ge|p-q\theta|$.
Otherwise the integer cross product with the nearer endpoint gives
$|L-u\theta|>1/q'$. In both cases multiplication by $\log 2>1/2$
gives $|L\log 2-u\log 3|>u^{-9}$. The analytic argument for
$u\ge2^{102}$ remains an external input.

The script \texttt{check\_ladder.py} brackets each root in the table by rational
endpoints of distance $10^{-16}$ and tests the lower-cap count through length 60.
The other word-count tests cover the paired range.
The numerical checks certify the displayed inequalities with integers and rationals, enclosing
$\log x$ for $x\ge1$ by $S\le\log x\le S+2z^{81}/(81(1-z^2))$ with $z=(x-1)/(x+1)$ and
$S=2\sum_{r=0}^{39}z^{2r+1}/(2r+1)$. In the entropy estimate $\theta>0.7095$ and $\HH$ decreases
above $1/2$, so $\HH(0.7095)/(2+0.7095)<0.3209$ suffices. The finite examples exercise the affine
identities, the lifted blocks including phase boundaries, and legal partial-map words; their role
is diagnostic. The scripts do not check the external theorem, certify the general proof, or search
seeds through the threshold. The threshold in Proposition~\ref{seed} is where its
counting estimate applies. A bare exponent bound supplies no numerical limit on the
exceptional denominators. The explicit Rhin row also supplies an inequality for all
$q\ge2$, a stronger input than its exponent alone, and it is that inequality, not the
exponent, which Section~\ref{sec:empty} uses. Rhin's improved exponent $7.616$ holds
only for sufficiently large $B$ with no stated threshold, so it is ineffective and is
used only in the finiteness ladder.

The approximation input \eqref{input} is external and is not reproved here. Its support is a Lean
formalisation of a real curve-period theorem released by OpenAI \cite{openai2026}, a verification
record for that development maintained by Sutherland \cite{sutherland2026}, and Huang's application
to ratios of logarithms of primes \cite[Section~4]{huang2026}. The revisions differ. The verification page records commit
\texttt{0a7d702ba75d}, while Huang's bibliography names \texttt{d8a83e95f278}. The record does not establish verification of Huang's revision. Both sources concern a single underlying theorem. The $M=2$ and $M=3$ applications rely on the indicated external
preprints. The classical rows and the general implication in Theorem~\ref{main}
remain valid without either recent input. Theorem~\ref{yahthm} uses \eqref{input}.

Lemma~\ref{segment}, Lemma~\ref{block}, the
exact word count and its limiting rate, Proposition~\ref{seed}, the occupation estimate
$N(Y)=O(Y^{0.321})$ in the proof of Theorem~\ref{yahthm}, and Proposition~\ref{escape} hold independently of \eqref{input}. The general
case of Terras's conjecture remains open.

No independent human referee report on this note, and no formal verification of it, has
been obtained. The programs certify the finite statements described above; the analytic
arguments, and the external estimates \eqref{P}, \eqref{E} and \eqref{input}, are not
certified by any program here.

\section*{AI assistance and author responsibility}
The author directed the research and takes responsibility for the results
and their presentation. ChatGPT (OpenAI) helped develop the mathematical
arguments, write verification code and draft the manuscript. Claude (Anthropic)
helped refine the proofs, review the code and reproduce the computations.
Both systems assisted with the literature review.

\end{document}